\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Testing Chowla correlations with one binary coordinate},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}

\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\htop}{h_{\rm top}}

\newcommand{\cD}{\mathcal D}

\newcommand{\cJ}{\mathcal J}
\newcommand{\pmone}{\{-1,1\}}
\newcommand{\HH}{H_2}
\newcommand{\Ber}{\mathsf B}

\begin{document}
\begin{center}
{\LARGE\bfseries Testing Chowla correlations\\[3pt]
with one binary coordinate\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Can one recover the vanishing of all Chowla correlations
from one extremal correlation? We construct a mixing binary
subshift whose coordinate has its smallest possible score
exactly on normal sign sequences. The score is the supremum,
over points of the subshift, of the upper limit of the
absolute correlation. The same coordinate also tests signs
on the $j$-free integers simultaneously for all $j\ge2$,
with an explicit minimum for each $j$. We allow arbitrary
asymptotically translation-invariant averaging weights.

For signs without zeros we determine the exact open
interval of possible minima at each topological entropy
between zero and $\log 2$. We can require that the finite
words asymptotically farthest from the language be precisely
those approaching uniform frequencies at every fixed length.
No finite graph suffices. For each finite list of sofic
shifts and rational local observations, a periodic sequence
reproduces all the normal scores.

The construction reads a high-order sign product by choosing
among a bounded number of words. Each choice changes a sparse
set of letters, which keeps the entropy under control even
in limits taken deep inside the words.

We also construct two mixing subshifts of the same entropy
and covering radius. The fair law is the unique farthest
stationary source for one. The other has no farthest
stationary source, although an individual input realizes
the worst distance.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.29em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{A test with one score}\label{sec:question}

A sign sequence is normal if each of the $2^k$ words of
length $k$ occurs with frequency $2^{-k}$, for every $k$.
Equivalently, all nonempty products of distinct translates
have mean zero. Can we test these infinitely many conditions
by asking how well the sequence correlates with points of
one binary subshift?

The following two-letter calculation suggests a way to do it.
If the available words are $(1,1)$ and $(-1,-1)$, the best
inner product with $(x_0,x_1)\in\pmone^2$ is
\[
                |x_0+x_1|=1+x_0x_1.
\]
With the two opposite-letter words it is $1-x_0x_1$.
Choose the better of the two \emph{lists} on average,
then the better word in that list at each use. The resulting
expectation is $1+|\E x_0x_1|$. Choosing the list anew
at every use would give two on every input and lose the test.

Three difficulties arise for larger sets of translates.
The sign product may involve arbitrarily many sites at
arbitrarily large distances. A family of test words indexed
by arbitrary sets of sites can already contain every finite
word in its language. And if some letters are zero, the cost
of a decision depends on the positions of the zeros.
We will construct short lists that retain the full sign
product, restrict the language inside long tests, and
calibrate the scores for infinitely many distributions of zeros.

\subsection{Inputs and averaging}

Write $T$ for the left shift and $\cL_n(Y)$ for the words
of length $n$ of a nonempty subshift $Y$, a closed
shift-invariant subset of a bilateral full shift. We use
natural logarithms, so
$\htop(Y)=\lim_n n^{-1}\log|\cL_n(Y)|$.
A binary subshift here uses the alphabet $\pmone$.
It is symmetric if $Y=-Y$ and mixing if every two words
in its language can be joined by a word of each sufficiently
large length.

Let $w=(w_N)$ be a sequence of probabilities on
$\N_0=\{0,1,\ldots\}$, extended by zero to $\Z$, with
\begin{equation}\label{eq:reiter}
             \sum_{n\in\Z}|w_N(n)-w_N(n-1)|\longrightarrow 0 .
\end{equation}
We call these Reiter averages. They include uniform averages
on intervals of increasing length and normalized harmonic
averages on $U<n\le V$ with $U\ge1$ and $V/U\to\infty$.
Write $\E_N u=\sum_n w_N(n)u_n$.
Each fixed translation changes the average of a bounded
sequence by $o(1)$. Also $\sup_n w_N(n)\to0$.

For $a\in\{-1,0,1\}^{\N_0}$ put
\begin{equation}\label{eq:score}
 R_Y^w(a)=\sup_{y\in Y}\limsup_{N\to\infty}
                         \left|\sum_{n\ge0} w_N(n)a_n y_n\right|.
\end{equation}
The point may depend on the input and the averaging sequence.
It is fixed before taking the upper limit. Our Chowla
condition is
\begin{equation}\label{eq:chowla}
      \lim_{N\to\infty}\E_N\prod_{s\in S}a_{n+s}=0
      \qquad(\varnothing\ne S\subset\N_0\text{ finite}).
\end{equation}
Here and below the averaging variable is $n$.
By the empirical laws of $a$ we mean
$\sum_n w_N(n)\delta_{T^na}$ after an arbitrary extension
to the left. All limit laws are stationary by~\eqref{eq:reiter},
and the limits are independent of this extension. For signs
we use normality relative to $w$, meaning convergence of these
laws to the fair Bernoulli law $\Ber$.

For each integer $j\ge2$ consider the $j$-free integers,
those divisible by no $j$-th power of a prime.
Their stationary mask $M^{(j)}$ is given by
\begin{equation}\label{eq:mirsky}
 M^{(j)}_n(U)=\ind_{\{U_p+n\ne0\bmod p^j\ \text{for all primes }p\}},
 \qquad U\in\prod_p\Z/p^j\Z
\end{equation}
with Haar probability and translation by one. At $j=2$
this is the squarefree or Mirsky mask. Include the
constant mask $M^{(\infty)}=1$ and write
$\mathcal I=\{2,3,\ldots\}\cup\{\infty\}$.
For each $M=M^{(j)}$ put
\[
  \rho_j=\E M_0,\qquad B_j=\E\max(M_0,M_1),\qquad
  x_j=B_j/\rho_j-1 .
\]
Thus $x_j$ is the probability that site one is inactive
given that site zero is active. For $j<\infty$,
\begin{equation}\label{eq:prob}
   \rho_j=\prod_p(1-p^{-j}),\qquad
   x_j=1-\prod_p\left(1-\frac1{p^j-1}\right).
\end{equation}
In particular $x_j$ decreases strictly to $x_\infty=0$.
Let $\nu_M$ denote the law of $M_n\xi_n$ with $\xi$
of law $\Ber$ independent of $M$.

\begin{thm}[All power-free masks]\label{th:both}
Let $0<t<1$ and $0<d_*<\min(t,1-t)$. For every
sufficiently small $\eta>0$ there is a symmetric mixing
binary subshift $Y$ of entropy $t\log 2$ with the following
property for every $w$ in~\eqref{eq:reiter} and every
$j\in\mathcal I$. If the empirical laws of $|a|$ tend to
the law of $M=M^{(j)}$, then
\begin{equation}\label{eq:two}
     R_Y^w(a)\ge b_M,\qquad
     b_M=\rho_j\big(t+d_*x_j-\eta x_j(x_2-x_j)\big).
\end{equation}
Equality holds exactly when~\eqref{eq:chowla} holds, or
equivalently when the empirical laws of $a$ tend to $\nu_M$.
For each countable list of input and averaging pairs, a
dense $G_\delta$ set of points of $Y$ attains the respective
suprema simultaneously.
\end{thm}

For the constant and squarefree masks the two scores
are independent of $\eta$. Write
$\rho=\rho_2=6/\pi^2$ and
$\rho_{\mathrm{adj}}=\prod_p(1-2/p^2)$, the latter being the
probability of two adjacent squarefree sites. The minima
are $t$ and $\rho t+(\rho-\rho_{\mathrm{adj}})d_*$, respectively.
For example $t=1/2$ and $d_*=1/8$ give $1/2$ and
$(5\rho-\rho_{\mathrm{adj}})/8$. In Section~\ref{sec:arith} these
numbers occur for Liouville signs, a four-sign product
and the M\"obius function. The arithmetic application
uses Vojdanovski's theorem \cite{V}. The question here
concerns arbitrary inputs, which need have neither sign
frequencies nor any multiplicative structure.

\subsection{Which thresholds can occur?}

Write $\HH(u)=-u\log u-(1-u)\log(1-u)$ with the continuous
endpoint values, and take its inverse on $[0,1/2]$. Put
\[
          C(h)=1-2\HH^{-1}(\log 2-h)\qquad (0\le h\le\log2).
\]
Call $Y$ a normality test at $\gamma$ if every sign sequence
has score at least $\gamma$ and equality characterizes
normality, for ordinary prefix averages.

\begin{thm}[Exact range]\label{th:range}
At each entropy $0<h<\log 2$, the possible thresholds
of binary normality tests are precisely
\begin{equation}\label{eq:range}
                2\HH^{-1}(h)<\gamma<C(h).
\end{equation}
Neither entropy endpoint admits a test. Every interior
pair in~\eqref{eq:range} can be realized by a symmetric
mixing subshift with the test property for all Reiter
averages and the simultaneous attainment of
Theorem~\ref{th:both}.
\end{thm}

The two strict inequalities reflect different obstructions.
At the lower endpoint a measure of maximal entropy on $Y$
would give positive mass to every word. At the upper
endpoint equality in the entropy estimate for a binary
channel would force a fair Bernoulli output.

There is also a finite version. For a word $u$ of length $n$
let
\[
   F_Y(u)=\frac1n\max_{v\in\cL_n(Y)}\sum_{j=0}^{n-1}u_jv_j .
\]
For sign words this is one minus twice the normalized
Hamming distance to $\cL_n(Y)$. By empirical laws of words
of lengths tending to infinity we mean ordinary sliding
frequencies at each fixed length. One may repeat each word
periodically when computing them.

\begin{thm}[Finite words]\label{th:finite}
For the systems constructed in
Theorems~\ref{th:both} and~\ref{th:range}, take any words $u$ of lengths tending
to infinity with the required limiting mask law. In
Theorem~\ref{th:range} use only sign words and put
$b_M=\gamma$. Then
\[
   \liminf F_Y(u)\ge b_M,\qquad
   F_Y(u)\longrightarrow b_M
       \quad\Longleftrightarrow\quad
   \text{the empirical laws of }u\text{ tend to }\nu_M .
\]
In particular the normalized covering radii of the sign
languages tend to $(1-b_{M^{(\infty)}})/2$ with the
corresponding unmasked threshold. The asymptotically
farthest words are exactly those approaching normal
frequencies.
\end{thm}

In particular, outside any weak neighborhood of $\nu_M$
the finite scores are bounded away from $b_M$, provided
the lengths are sufficiently large and the mask laws
sufficiently close to the prescribed one. Otherwise
a sequence of counterexamples would contradict
Theorem~\ref{th:finite}.

\subsection{Is there a farthest stationary source?}

Suppose $a$ now has a stationary law $\nu$ on the sign
shift. Set $D_Y(\nu)$ equal to the least probability
of a mismatch at zero, over stationary joinings of $\nu$
with a process taking values in $Y$. One might expect
that a law maximizing this distance always exists. This
is an instance of Young's Question~1 in adversarial
ergodic optimization \cite[p.~3]{Young}.

\begin{thm}\label{th:distance}
For every $h,\gamma$ as in~\eqref{eq:range}, there are
two symmetric mixing binary subshifts of entropy $h$ and
limiting normalized covering radius $d=(1-\gamma)/2$
with $\sup_\nu D_Y(\nu)=d$. For the first subshift the
fair Bernoulli law is the unique maximizer. For the
second there is no maximizing law.

In both cases every sign sequence has a response in the
subshift at limiting Hamming distance $d$, and there is
a normal sequence against which every response has lower
limiting distance at least $d$.
\end{thm}

Thus even for the coordinate mismatch on a product of
mixing subshifts, a worst individual input can exist
without a worst stationary input law. In the first
example the unique maximizing law has full support.
Young's subordination principle
\cite[Corollary~3.13]{Young} for mixing shifts of finite
type would then force all laws to maximize. The example
shows why one cannot replace that hypothesis by
topological mixing alone. The second part of Young's
question concerns the choice of an ergodic maximizer
when some maximizer exists. We recall in
Section~\ref{sec:dist} why this choice is always possible.

\subsection{Relation to coding and normality tests}

Elimelech, Meyerovitch and Schwartz \cite[Theorem~19]{EMS}
identify the essential covering radius of a constrained
system for an ergodic source with a minimum mismatch
probability over stationary extensions. Their constrained
systems are sofic. We prove the form of the stationary
word formula we need directly for arbitrary subshifts. For the fair sign
source, that gives the stationary form of the typical
distance used here. We prescribe the entropy and this
distance while requiring the fair law to be the unique
limiting law of asymptotically farthest words. We also
need a realization on a \emph{given} infinite input by a
point of a fixed system. Optimizing separately at each
length does not in general produce such a point.

Kieffer and Liao \cite{KL} compute expected Hamming distortion
for finite trellises by a normalized Viterbi recursion.
Meyerovitch and Young \cite[Theorems~A and B]{MY}
establish rationality
and computability of the worst-case covering radius for
primitive sofic shifts. In Section~\ref{sec:graphs} we
use the recursion to reproduce the typical values by
one periodic input. This excludes every finite family of
sofic coordinate tests. Rauzy's noise criterion
\cite[pp.~211--212]{Rauzy} already identifies normality
by an extremal prediction error. It uses predictors with
arbitrarily long finite contexts. Becher, Carton and
Figueira \cite[Theorem~1]{BCF} give sharp comparisons
between these errors and block entropy. For finite-state
betting and prediction see also
\cite[Theorem~1 and Corollary~8]{BCG} and
\cite[Theorems~1--3]{CFBM}. Here a response may be
chosen with knowledge of the entire input, subject to a
single prescribed language.

The entropy cost $C(h)$ comes from binary coding with
Hamming distortion \cite{Shannon}. It also occurs in
extremal correlation problems allowing changes of
observation or of the underlying system
\cite{Pouly,Models,Bohr}. In particular a binary coordinate
can detect an extensive class of weights through nonzero
correlation \cite{Bohr}. The present construction uses
the \emph{minimum} of a positive score to distinguish
one law from all others. Theorem~\ref{th:both} makes this
distinction for an infinite family of mask laws with the
same space and coordinate.

Section~\ref{sec:transfer} gives a way to convert stationary
inequalities into pointwise ones. Sections~\ref{sec:parity}
and~\ref{sec:calendar} construct the decisions and their
schedule. Section~\ref{sec:closure} controls the words
added by taking closures. Section~\ref{sec:thresholds}
treats the full range~\eqref{eq:range}. Section~\ref{sec:dist}
modifies the construction to remove every maximizing law.

\section{Why finite graphs cannot give the test}\label{sec:graphs}

A sofic subshift consists of the labels of bilateral walks
in a finite directed graph. A local observation depends on
only finitely many coordinates. For a real observation $f$
write $R^w_{Y,f}$ for~\eqref{eq:score} with $y_n$ replaced
by $f(T^ny)$.

\begin{thm}\label{th:graph}
Fix a finite list $(Y_i,f_i)$ of sofic subshifts and
rational-valued local observations, and fix $k\ge1$.
There is a periodic sign sequence $p$ with frequency
$2^{-k}$ for every word of length $k$, such that
\[
                R^w_{Y_i,f_i}(p)=R^w_{Y_i,f_i}(a)
\]
for every $i$, every $w$ satisfying~\eqref{eq:reiter}
and every sign sequence $a$ normal for $w$. The common
values are computable rationals. In particular no sofic
subshift is a normality test.
\end{thm}

\begin{proof}
By passing to higher blocks, clearing denominators and
including both signs of each observation, we can work
with integer edge labels and signed maxima. Every forward
walk eventually stays in a strongly connected component
containing a cycle. Extend its tail to the left in that
component. Such a change on a finite initial part of a
forward name does not affect the limits. We can therefore
optimize over the individual components and take a finite
maximum.

\subsect{One clock for all the graphs}
Take $m$ a common multiple of all component periods, large
enough that every two vertices in the same cyclic class
are joined by a walk of length $m$ inside the component.
This uses primitivity on each class for the return power
of the adjacency matrix. Index by $j$ the choices of graph,
sign, component and initial class. For a block $x$ of
$m$ input signs let $A_j(x)_{uv}$ be the best sum over
walks of length $m$ from $u$ to $v$ in this class at their
two endpoints. All entries are finite integers in $[-B_0,B_0]$
for some common $B_0$.

For a list of $L$ input blocks write $G_j$ for the best total,
with endpoints free in the class. Iterate the update
\[
        d'_v=\max_u(d_u+A_j(x)_{uv}),\qquad
        \ell_j=\max_v d'_v,\qquad d_v\gets d'_v-\ell_j .
\]
Starting with $d=0$, the increments $\ell_j$ sum to $G_j$.
Every new state lies in $[-2B_0,0]$ and is integral.
From any such state the sum differs from $G_j$ by at
most $2B_0$, by monotonicity and commutation of the
unnormalized update with addition of constants.
This is the finite-state normalization in
\cite[Lemma~1 and Theorem~1]{KL} in score form.

There is also a single forward walk whose score on
\emph{every} interval of blocks is within $4B_0$ of $G_j$
on that interval. Maximize on increasing prefixes and
extract a limit. On each subinterval the walk is optimal
for its own endpoints, by replacement. Any optimal free
walk can be given those endpoints by changing just the
first and last blocks, at cost at most $4B_0$ in total.
The length-one case uses one change. The walk extends
to the left in the component.

\subsect{The value on every normal input}
Let $X_1,X_2,\ldots$ be independent uniform blocks and set
\[
        c_j=\lim_{L\to\infty}\frac{\E G_j(X_1,\ldots,X_L)}{mL},
\]
which exists by subadditivity. For a normal input the same
word laws hold along any fixed residue class of starts,
with the weights restricted and renormalized. Indeed the
class modulo $d$ has mass tending to $1/d$. Any limit
on it is invariant under $T^d$ and absolutely continuous
with respect to $\Ber$, which is ergodic under $T^d$.

Partition time into intervals of length $mL$. For fixed
$m,L$, replacing each weight by the average weight of
its interval costs $o(1)$ in $\ell^1$ by~\eqref{eq:reiter}.
Thus the limiting upper bound on the score is the displayed
expectation divided by $mL$, and the single walk just
constructed comes within $4B_0/(mL)$ of it. Let $L$ tend
to infinity. This gives $c_j$ and hence, by taking the
appropriate maxima and undoing the scaling, the stated
values for the list.

\subsect{Closing up the typical values}
Run all the normalized recursions in parallel and keep
the last $k-1$ input signs as additional memory. Count
on each transition all occurrences of each $k$-word
ending in the new block. Give the $2^m$ possible input
blocks equal transition probabilities. Take a recurrent
class of this finite chain. Its stationary distribution
is rational, and the resulting stationary flow is positive
on each labeled edge of the class.

Under this flow the successive inputs are independent
uniform blocks. The mean of $\ell_j$ is $mc_j$, by
the bound $2B_0$ for an arbitrary initial state applied
to a long run. Each $k$-word has mean count $m2^{-k}$
per transition. Multiply the stationary edge flow by a
common denominator and take an Euler circuit of the
resulting directed multigraph. Reading its input blocks
in a loop gives $p$. Its cyclic memory is correct because
the circuit closes.

On any interval of $L$ blocks the periodic increments
now total $mLc_j+O(1)$, uniformly in the starting block.
The estimates $2B_0$ and $4B_0$ give the same conclusion
for the best free value and for the single walk above.
Smoothing the weights on fixed intervals and then taking
$L\to\infty$ proves the assertion for every $w$. The
periodic input cannot be normal.
\end{proof}

\begin{cor}\label{cor:graphfinite}
No binary sofic shift can have the finite-word property
of Theorem~\ref{th:finite} for sign inputs.
\end{cor}

\begin{proof}
Use the same periodic input and only the positive
orientation of the coordinate for the signed maxima
$F_Y$. On the periodic input, scores in a fixed component
and class over every interval of full blocks have
optimal total equal to its length in letters times
$c_j$, up to bounded error. A path of arbitrary length
can change components only a bounded number of times.
Thus the finite prefix maxima converge after normalization
to the largest of these $c_j$.

The same holds for a normal input with ordinary prefix
averages. For the lower bound stay in one component.
For the upper bound split a maximizing path at changes
of component, discarding at most two partial $m$-blocks
per piece. Pass to a subsequence with fixed components
and classes and converging proportions of the total
length. Any piece of positive limiting proportion has
the same normal statistics on every fixed grid as the
full prefixes, by subtracting prefix sums. The upper
bound in the proof of Theorem~\ref{th:graph}, applied
on these pieces, gives at most the largest $c_j$.
The remaining pieces have negligible total length.
The normal and periodic prefixes therefore have the
same limiting distance.
\end{proof}

\section{From stationary bounds to one orbit}\label{sec:transfer}

For an input law $\nu$ on the ternary shift and a binary
subshift $Z$, define
\[
       \cJ_Z(\nu)=\max_\lambda\int A_0 y_0\dd\lambda(A,y),
\]
where $\lambda$ ranges over stationary joint laws with
first marginal $\nu$ and second marginal supported on
$Z$. The maximum exists by compactness. If $Z$ is
symmetric, it is also the maximum in absolute value.
We use the variational principle for entropy and the
ergodic decomposition of invariant probabilities in their
standard forms \cite{Walters}. In particular, a bound
on the entropy of every ergodic law gives a topological
entropy bound. In a decomposition of a joining with a
fixed ergodic input, almost every component retains that
input marginal.

For use below, stationary laws lift along continuous
factor maps of compact metric systems. Indeed the image
of the probability simplex is compact and contains all
finitely supported laws. After lifting, take Ces\`aro
averages and a weak limit to obtain stationarity. The
same argument works while retaining other coordinates.

\subsection{A choice of block lengths}

For $T_0\ge1$ let $[Z,T_0]$ consist of arbitrary bilateral
concatenations of words in $\cL_{T_0}(Z)$, allowing any one
global phase modulo $T_0$. This subshift contains $Z$ and
has entropy $T_0^{-1}\log|\cL_{T_0}(Z)|$. The formula
follows by counting complete blocks and at most two
partial blocks.

\begin{lem}\label{lem:grid}
Suppose $Z$ is symmetric, $\htop(Z)<h$ and
$\cJ_Z(\nu_M)<b_M$ for each of the reference laws being
used, either the fair law alone or all the laws in
Theorem~\ref{th:both}. For every sufficiently large prime
$T_0$, the subshift $[Z,T_0]$ has entropy at most $h$ and
$\cJ_{[Z,T_0]}(\nu_M)\le b_M$ for all these laws.
\end{lem}

\begin{proof}
The entropy assertion follows from the formula above. For
any stationary law $\nu$,
\begin{equation}\label{eq:stationary}
 \int F_Z(A_{[0,L)})\dd\nu\ge\cJ_Z(\nu),\qquad
 \lim_{L\to\infty}\int F_Z(A_{[0,L)})\dd\nu=\cJ_Z(\nu).
\end{equation}
The inequality follows by averaging a stationary joining.
For the reverse bound in the limit, extend a maximizing
word for each input word to a point of $Z$, average the
joint law over $L$ shifts and take a limit. The limit is
stationary and gives the claimed bound.

Lift a stationary joining with $[Z,T_0]$ to include the
phase. Its score is bounded by the conditional expectation
of $F_Z(A_{[0,T_0)})$ given a block start at zero, by
averaging through one block. The conditional input law is
$T^{T_0}$-invariant and absolutely continuous with respect
to $\nu_M$. For the fair law this leaves it unchanged.
For $M=M^{(j)}$ with $j<\infty$, the difference between the conditional
and unconditional expectations is at most $2/T_0$.

To see this, lift the conditional law to the product of
the residues~\eqref{eq:mirsky} and the fair signs by
pulling back its density. This density is invariant under
the step $T_0$. For a prime $T_0$, the ergodic components
of that step are indexed by the value of
$U_{T_0}\bmod T_0$. On finite residue projections this
follows from the Chinese remainder theorem, hence on the
product by approximation. Adjoining the mixing sign shift
preserves ergodicity on each component. Couple any such
component with the original law by changing only
$U_{T_0}\bmod T_0^j$. In $T_0$ sites, each of the two
values of that residue excludes at most one site. The
input changes by at most two in total $\ell^1$ norm,
so the normalized maximum changes by at most $2/T_0$.
This also works for mixtures of components.

The bounds are uniform in the mask for all sufficiently
large primes. Indeed the laws $\nu_{M^{(j)}}$ form a
compact family, since the probability of any zero in
a fixed window tends to zero as $j\to\infty$. The
thresholds are continuous on it. If the assertion failed
along increasing primes, extract a convergent subsequence
of the input laws. As in~\eqref{eq:stationary}, average
the maximizing words of $Z$ and pass to a joint limit.
Its first marginal is the limiting law, and the loss
$2/T_0$ vanishes. The score would be at least the limiting
threshold, contrary to the strict inequality for that law.
\end{proof}

\begin{lem}\label{lem:lower}
Let a symmetric subshift $Y$ contain $[Z,T_0]$.
If $\nu$ is a limit law of the input along a subsequence
of Reiter averages, then $R_Y^w(a)\ge\cJ_Z(\nu)$. For a
sequence of finite words with empirical laws tending
to $\nu$, one has $\liminf F_Y(u)\ge\cJ_Z(\nu)$.
\end{lem}

\begin{proof}
For each of the $T_0$ phases maximize separately on every
block of the \emph{given} input, using some extension of
the input to the left. This produces $T_0$ points of the concatenation system,
one for each alignment.
The average of their signed scores at stage $N$ differs
from
\[
          \sum_n w_N(n)F_Z(a_{[n,n+T_0)})
\]
by $o(1)$. Indeed in the double sum one can move the
weight at each position to the start of its block by
\eqref{eq:reiter}, since $T_0$ is fixed. Along the
subsequence, the displayed quantity tends to the integral
in~\eqref{eq:stationary} at length $T_0$. At least one
alignment gives the lower bound in upper limit. For a
finite word average the scores over the alignments with
the uniform weights on that word. The two ends cost
$O(T_0/|u|)$ and a best alignment can be used at each
length.
\end{proof}

Here the points in the proof are fixed as the averaging
index varies. They need not be periodic. In the other
direction, if $\cJ_Y(\nu_M)\le b_M$, then convergence of
the empirical laws to $\nu_M$ gives the upper bound $b_M$
in~\eqref{eq:score} by taking joint limit laws.
The same upper bound holds in limit superior for
$F_Y(u)$ by extending each maximizing word, averaging
over the length of $u$ and passing to a limit.

\subsection{Mixing and simultaneous attainment}

The systems obtained by taking limits of the concatenation
systems may have many disjoint pieces. We finish each
construction with the following operation.

\begin{lem}\label{lem:cuts}
Any symmetric binary subshift $W$ is contained in a
symmetric mixing binary subshift $Y$ with the same
invariant probabilities. For every $y\in Y$ and every
nonempty cylinder of $Y$, some point in the cylinder
agrees with $y$ at all sufficiently large indices.
Consequently the simultaneous attainment assertion of
Theorem~\ref{th:both} holds for $Y$.
\end{lem}

\begin{proof}
Mark cuts on edges between letters. Require at most
$\lfloor\sqrt N\rfloor$ cuts on each interval of $N$
edges and require every uncut finite piece to belong to
the language of $W$. The marked space is compact. Let $Y$
be its projection to the letters. Under any invariant
lift the probability of a cut on a given edge is at most
$N^{-1/2}$ for every $N$, so there are almost surely
no cuts.

For mixing, preserve witnesses for the internal cuts
of two prescribed words. Extend their end pieces by
points of $W$ and place two new cuts, with a word of
$W$ between them. Extend the outer sides without further
cuts. Separate the two old groups and the two new cuts
so that any interval seeing more than one group has
length at least the square of the total number of cuts.
An interval meeting a single group already satisfies
the rule. This works for every sufficiently large gap.

For the tail assertion, prescribe a word in the cylinder
and keep its internal cuts. If the desired tail is
eventually uncut, glue as above. Otherwise choose a
witness for $y$ with infinitely many cuts to the right.
Extend the last piece of the prescribed word until a
distant cut of $y$, and use that cut to enter the tail
at the original indices. Skip at least as many cuts of
$y$ between the end of the word and this joining cut
as there are internal cuts of the prescribed word.
An interval containing an internal cut and the joining
cut then has no more cuts than it had in $y$. The rule
holds on either side separately.

Changing a finite initial portion of a forward name
does not affect~\eqref{eq:score}. For any level strictly
below the supremum, the points whose absolute averages
exceed it at arbitrarily large indices form a dense
$G_\delta$. Each individual average is continuous, even
for weights of infinite support, by uniform convergence.
Intersect over countably many levels and inputs.
\end{proof}

\section{Reading a sign product with sparse changes}\label{sec:parity}

We first reduce the test to a conditional moment of even
order. Then we construct a list of words that sees this
moment while allowing little freedom in the interior
of a long test.

\subsection{Finding an even moment}

The rotation of the residues in~\eqref{eq:mirsky} is
ergodic by the Chinese remainder theorem on finite
projections. It has zero entropy, as an inverse limit
of finite rotations. These facts pass to the mask.
The reference law $\nu_M$ is ergodic since adjoining
the mixing fair signs preserves ergodicity.

We will repeatedly use independence of a fair Bernoulli
process from any zero entropy process in a stationary
joining. Here is the finite-alphabet argument. A stationary
finite-alphabet process $Z$ of zero entropy has its entire
future determined by its strict past modulo null sets.
For a stationary pair $(\xi,Z)$ with $\xi$ fair Bernoulli,
\[
 \log 2\le h(\xi,Z)=
 H(\xi_0\mid \xi_{(-\infty,0)},Z_{\Z})\le\log 2 .
\]
The equality of the conditional law with the fair law,
iterated in time, proves independence. For a general
zero entropy partner use all finite measurable partitions
and their names.

\begin{lem}\label{lem:mom}
Suppose $A$ is stationary with $|A|$ distributed as one
of the masks in Theorem~\ref{th:both}.
\begin{enumerate}
\item If all its nonempty products of distinct coordinates
have zero mean, its law is $\nu_M$.
\item Lift $A$ to a joint stationary law with the residues
$U$ inducing $|A|$, using a trivial $U$ for the constant
mask. If its law differs from $\nu_M$, there is a finite
set $S\subset\N_0$ of positive even cardinality, with
$\min S=0$, such that
\[
        m_S(U)=\E\left(\prod_{j\in S} A_j\mid U\right)
\]
is nonzero on a set of positive measure.
\end{enumerate}
\end{lem}

\begin{proof}
Fill the zeros with independent fair signs. All the stated
moments of the completed sequence still vanish, by
conditioning on $A$. Fourier inversion on each sign cube
gives the fair Bernoulli law. Its independence from the
mask proves the first part.

For the second part one can lift by taking the relatively
independent joining over the mask, that is, sample the
two extensions independently given their common mask.
Suppose all conditional moments of positive even order
vanish. For any odd set $F$, average the variables
\[
    \sgn(m_F(U+t))\prod_{j\in F}A_{j+t},
    \qquad 1\le t\le L,
\]
using the residue translation, or the identity on a
trivial base. Each has mean $\E|m_F|$. Disjoint translates
give zero cross terms by the conditional hypothesis.
The second moment of the average is $O_F(1/L)$, so
$m_F=0$ almost surely. The first part now applies.
Stationarity permits translation of the set found to
start at zero.
\end{proof}

Thus for the inputs of Theorem~\ref{th:both}, condition
\eqref{eq:chowla} is equivalent to convergence to the
reference law, by applying the lemma to every limit law.
The converse follows by conditioning on the mask.
In particular, one obtains vanishing also for products
involving squares, provided at least one exponent is
odd. The zero entropy assumption on the mask matters.
In \cite[Example~5.6]{EKLR}, $A_n=\xi_n\ind_{\{\xi_{n+1}=1\}}$
has vanishing products on distinct indices, yet
$\E A_0^2 A_1=1/4$. Its mask is itself Bernoulli.

\subsection{A list for each support}

Fix an integer $b\ge2$ and an irrational $\zeta$. For
$S$ as in Lemma~\ref{lem:mom}, put $k=|S|$. For a list
$v^1,\ldots,v^r$ of sign vectors on $S$ set
\[
 H_S(x)=\max_{1\le i\le r}\sum_{j\in S}v^i_jx_j,\qquad
 a_S=\E H_S(\xi),\qquad
 \ell_S=\E\left[ H_S(\xi)\prod_{j\in S}\xi_j\right],
\]
where $\xi$ denotes independent fair signs.

\begin{lem}\label{lem:lists}
One can choose distinct vectors with
\begin{equation}\label{eq:lists}
       2\le r\le b+2,\qquad a_S\ge\log_2 r,\qquad \ell_S\ne0
\end{equation}
so that, in each vector, all negative sites except at most
$K_b$ lie among the visits of $j\zeta\bmod1$ to a single
interval of length $1/b$. The constant $K_b$ depends
only on $b$. Reversing coordinate zero in all the vectors
preserves $a_S$ and reverses $\ell_S$, at the cost of
at most one more exceptional site.
\end{lem}

\begin{proof}
For bounded $k$ we take the two constant sign vectors,
giving $H_S(x)=|\sum_jx_j|$. Its fair expectation is at
least one by convexity on adding independent signs.
Its top coefficient is
\[
      (-1)^{k/2-1}2^{2-k}\binom{k-2}{k/2-1}.
\]
Indeed averaging against the product of the last two
signs gives the indicator that the other $k-2$ sum to
zero, and their product then has the displayed sign.

For large $k$, partition $S$ according to the $b$ equal
half-open intervals visited by $j\zeta$. From each odd
class remove one element. The removed elements, if any,
form one new even class. Drop empty classes. If the
number of classes is odd, split two sites off a class
of size at least four, possible for $k>2(b+1)$. We now
have an even number $r$ of nonempty classes $S_i$, each
of even size $m_i$. Each is contained in a rotation
interval as required, or has size at most $b$.

Let $v^i$ be negative precisely on $S_i$. Writing
$L_i=\sum_{j\in S_i}x_j$, we get
\begin{equation}\label{eq:choice}
               H_S(x)=\sum_{j\in S}x_j-2\min_i L_i.
\end{equation}
The linear part has zero top coefficient. Reversing
all signs preserves their product, so $\ell_S$ is the
top coefficient of $2\max_i L_i$. To see its sign, set
\[
 G_m(u)=\E\left[\left(\prod_{j=1}^m\xi_j\right)
                         \ind_{\{\sum_{j=1}^m \xi_j\le u\}}\right].
\]
Integrate the distribution function of the maximum
against the product of the signs. The constant at the
upper endpoint integrates to zero against this product,
and independence gives
\begin{equation}\label{eq:integral}
                      \ell_S=-2\int_{\R}\prod_{i=1}^r G_{m_i}(u)\dd u.
\end{equation}
For even $m$ and integer $q$, on $[2q,2q+2)$ a partial
alternating binomial sum gives
\[
       G_m(u)=2^{-m}(-1)^{m/2+q}\binom{m-1}{m/2+q}
\]
when $0\le m/2+q<m$, and zero otherwise. Thus the
integrand in~\eqref{eq:integral} has sign $(-1)^{k/2}$
wherever nonzero, since $r$ is even. It is nonzero on
$[0,2)$.

Finally, order the classes with $m_1$ largest. By symmetry
and the fourth moment bound for independent signs,
\[
 a_S=2\E\max_i L_i\ge\E|L_1-L_2|
                \ge\sqrt{(m_1+m_2)/3}\ge\sqrt{k/(3(b+2))}.
\]
The middle lower bound follows by interpolating the first
and fourth moments to bound the second. For $k$ above a
constant $K_b>2(b+1)$ this suffices for~\eqref{eq:lists}.
Use the two constant vectors up to this cutoff. The
coordinate reversal assertion follows by a change of
variable under the uniform law.
\end{proof}

\subsect{Four pairs}
As a sample of~\eqref{eq:choice}, take four classes
of two sites each. The four words change only one pair
from the all-positive word. In~\eqref{eq:integral},
$G_2$ equals $1/4$ on $[-2,0)$ and $-1/4$ on $[0,2)$.
Thus $\ell_S=-2\cdot4/4^4=-1/32$. This decision can
see the product of all eight signs although no word
changes more than two letters. The general construction
also controls the locations of the changes.

\subsection{Where the gain occurs}

On any fixed mask of the $k$ letters, the expected value
of $H_S$ on fair signs at the active sites and zeros
elsewhere is at most $a_S$. This follows by Jensen's
inequality on filling the zeros, since a maximum of
linear forms is convex. The same holds after either
orientation change in Lemma~\ref{lem:lists}.

For a nonreference law take $S$ of smallest positive
even cardinality given by Lemma~\ref{lem:mom}. Use
\[
                   H_S^+(x)=\tfrac12(H_S(x)+H_S(-x)).
\]
This is nonnegative, being half the range of the inner
products with the list.
On the event where all of $S$ is active, Fourier expansion
on the cube and minimality give
\[
             \E(H_S^+(A_S)\mid U)=a_S+\ell_S m_S(U).
\]
Only even degrees occur, and all proper nonconstant
even terms disappear. The notation $A_S$ here means the
vector of letters. On a set of positive measure $m_S$
is bounded away from zero with a fixed sign, and there
all sites must be active. Reverse coordinate zero if
needed. By martingale convergence on increasing finite
residue projections, there is a cylinder $D$ specifying
one value of $U$ modulo a finite product $Q_0$ of the
moduli in~\eqref{eq:mirsky}, and some $\kappa>0$, such that
\begin{equation}\label{eq:gain}
                    \E(H_S^+(A_S)\mid D)>a_S+\kappa .
\end{equation}
In this last expectation the actual zeros are included.
For the constant mask take $Q_0=1$ and the whole space.

We will realize the average of the two scores in $H_S^+$
by comparing two \emph{global} orientations. An independent
orientation inside every test could reveal the arbitrary
support $S$ just by flipping all letters on it.

\section{Calibrating infinitely many minimum scores}\label{sec:calendar}

Fix $t,d_*$ as in Theorem~\ref{th:both} and take $b$ in
Lemma~\ref{lem:lists} so large that $1/b<t$. We use
two types of pairs with different responses to zeros.
On a free pair we choose both letters, earning one for
each active site. On a tied pair we choose $(s,es)$
where $s$ is free and $e$ is fixed globally. On fair
signs the expected gain of the tied pair is one whenever
at least one site is active. If free pairs have frequency
$p/2$ per site and tied pairs have frequency $d$, this
suggests the background score
\[
    \rho_j p+B_j d=\rho_j(p+d+x_jd).
\]
We will check this even for shifts of the mask correlated
with the alignment of the pairs. The expression after
division by $\rho_j$ is affine in $x_j$, so it can serve
as a tangent line to a strictly convex curve of scores.

\subsection{Making room for the tests}

Put $\Sigma=\{x_j:j\in\mathcal I\}$ and
\[
       g(x)=t+d_*x-\eta x(x_2-x).
\]
The set $\Sigma$ is compact, and $\rho_j$ is a continuous
function of $x_j$ on it. At a point $\sigma\in\Sigma$,
the tangent line to $g$ has slope and intercept
\[
       d_\sigma=g'(\sigma),\qquad
       p_\sigma+d_\sigma=t-\eta\sigma^2 .
\]
Take $\eta>0$ small enough to have
$p_\sigma,d_\sigma>0$ and $p_\sigma+2d_\sigma<1$
uniformly on $\Sigma$. For example it suffices that
$3\eta<\min(d_*,t-d_*,1-t-d_*)$.

Suppose we want to insert tests costing $u$ per site
in fair score, regardless of the mask. To keep each
score below $\rho_jg(x_j)$, reduce $p_\sigma$ by
\begin{equation}\label{eq:reserve}
       L_\sigma(u)=
          \max_{j\in\mathcal I}
                   \big(u/\rho_j-\eta(x_j-\sigma)^2\big).
\end{equation}
This is the required reduction since the vertical distance
from the tangent to the curve is $\eta(x-\sigma)^2$.
For $\sigma=x_i$,
\begin{equation}\label{eq:small}
 u\le u/\rho_i\le L_\sigma(u)\le u/\rho_2,\qquad
 L_\sigma(u)=u/\rho_i+o_\sigma(u)
                       \quad(u\downarrow0).
\end{equation}
Indeed maximizing abscissae in~\eqref{eq:reserve}
must tend to $\sigma$. This also proves the last estimate
at the accumulation point $\sigma=0$.

List all pairs $(S,\sigma)$ with $S\subset\N_0$ of
positive even cardinality, $\min S=0$ and $\sigma\in\Sigma$,
each occurring infinitely often. At stage $l$ let $L$
be the smallest even positive integer with $S\subset[0,L)$.
Choose an even period $Q>2L$ divisible by every $p^l$
for primes $p\le l$. Choose positive $\alpha\to0$ with
$p_\sigma+2d_\sigma<1-\alpha$ for all $\sigma$. Set
\begin{equation}\label{eq:cal}
  w_*=\alpha/Q,\qquad \Delta=w_*^2,\qquad
  d=d_\sigma,\qquad p=p_\sigma-L_\sigma(w_*a_S)-\Delta .
\end{equation}
Increase $Q$ to ensure $p>0$, $Q\to\infty$ and $L/Q\to0$.
Since $a_S\le L$, we have $p-p_\sigma\to0$.
For all $j$ and $M=M^{(j)}$,
\begin{equation}\label{eq:calibrated}
       \rho_j p+B_jd+w_*a_S\le b_M-\rho_j\Delta.
\end{equation}
At fixed $S$ and $\sigma=x_j$, the difference of the
two sides is $o(w_*)$ by~\eqref{eq:small}. Only the
target mask at that stage needs this last estimate.

Use a phase $(r,z)\in\Z/Q\Z\times\T$, advanced by
$(1,\omega)$ at each site, for a fixed irrational $\omega$.
At a site with $r=0$ and $z\in[0,\alpha)$ put a test
interval of length $L$ starting there. Its frequency of
starts is $w_*$. All other sites are paired, with the
first site of a pair at an even residue. Both $Q$ and $L$
are even. The following rules assign letters to a point
of the binary shift.

\begin{itemize}
\item In each test choose one of the vectors of
Lemma~\ref{lem:lists} on $S$, putting $+1$ elsewhere
in the interval. The option of reversing coordinate
zero of the list is fixed once for all tests.
\item At each even residue $r$, represented in $[0,Q)$,
remove from the circle $I_r=[0,\alpha)+r\omega$ if $r<L$,
and remove nothing otherwise. The removed phases are
exactly those occupied by a test. In the remaining part
of $[0,1)$ use the first portion of measure $p$ for
free pairs, the next portion of measure $2d$ for tied
pairs, and put $(1,1)$ on the rest. Use a single orientation
$e$ for all tied pairs.
\item Allow one global reversal of all letters. The
choices on separate free pairs, tied pairs and tests
are otherwise independent choices of words.
\end{itemize}

Take the closure of all these outputs over all phases
and choices to obtain $Z_l$. One may keep a compact
extension recording the phase, the schedule of pair
types and test starts, and the global choices, by taking
the closure before projecting. For each stage there
are $O_l(n+1)$ schedule words of length $n$. Indeed for
each starting residue, one cuts the circle at the shifted
endpoints of finitely many intervals per site, also
allowing the endpoints themselves. The phase has a
unique invariant probability, uniform on the product,
by irrationality on each return to a residue. The
schedule is unambiguous almost everywhere for this
probability. Frequencies of pair types and test starts
on long intervals converge uniformly over phases, by
uniform distribution on the circle for intervals.
These statements also hold for the closed schedule
space, with any boundary ambiguities of zero frequency.

It follows by counting whole pairs and tests that,
with $r_S$ the size of the list,
\begin{equation}\label{eq:calent}
 \frac{\htop(Z_l)}{\log 2}
       =p+d+w_*\log_2 r_S
       \le t-\eta\sigma^2-\Delta .
\end{equation}
The free pair frequency is $p/2$ and the tied pair
frequency is $d$. For the lower bound fix one schedule,
since distinct choices on whole pieces give distinct
words. Partial pieces have bounded cost for fixed $l$.
Here the inequality uses $L_\sigma(w_*a_S)\ge w_*a_S$
and~\eqref{eq:lists}. The entropies tend to $t\log 2$
along the stages with $\sigma=0$.

\subsection{The upper bound on reference inputs}

Fix $j\in\mathcal I$ and $M=M^{(j)}$.
Lift any stationary joining with $Z_l$ to the schedule
and to the mask residues. Pass to an ergodic component. The global choices are
constant there, and the input and residue marginals
keep their prescribed ergodic laws. Now complete the
input on the zeros by independent fair signs. This
gives a fair Bernoulli process, independent of all
the phase and mask data jointly by the zero entropy
argument in Section~\ref{sec:parity}.

The circle phase is independent of the pair $(r,U)$.
Indeed after conditioning on $r$ and any finite projection
of $U$, its distribution is invariant under a nonzero
integer multiple of the irrational rotation. We make
no independence assumption between $r$ and $U$.
Here it is important that the two pair types have the
same prescribed probabilities $p,2d$ at \emph{each}
even residue.

Suppose first that $j<\infty$. Conditional on $r$ being
even, averaging over all even residues, the distribution
of $U$ is invariant under addition of two. On finite
projections including $2^j$ this gives a mixture of
the two uniform laws on the classes of parity. Under
either such law,
\begin{equation}\label{eq:pair}
       \E(M_0+M_1)=2\rho_j,\qquad
       \E M_0 M_1=\prod_q(1-2/q^j)
\end{equation}
where $q$ runs over the primes. For the first equality
the two sites encounter opposite parities. For the
second the two excluded residues modulo $2^j$ are
consecutive, one of each parity. The odd prime powers
contribute their usual factors. Passing to the infinite
product proves~\eqref{eq:pair}. Thus the presence of at
least one active site still has probability $B_j$.
The constant mask case is immediate.

A free pair earns at most $M_0+M_1$. On a tied pair
the expectation of $|A_0+eA_1|$ conditional on these
mask letters is $\max(M_0,M_1)$. Thus the contributions
per site are at most $\rho_j p$ and $B_jd$. Fixed letters
give zero. Each test earns at most $a_S$ in conditional
expectation by convexity, including when its starting
residue selects a special distribution of zeros. These
contributions are per site after counting each piece
at its start and summing over its positions by stationarity.
By~\eqref{eq:calibrated},
\begin{equation}\label{eq:stageupper}
                 \cJ_{Z_l}(\nu_M)\le b_M-\rho_j\Delta .
\end{equation}

\subsection{Exceeding the threshold for every other law}

Let $\nu$ be a stationary input law with mask $M=M^{(j)}$,
different from $\nu_M$. Use $S,Q_0,D,\kappa$ from
\eqref{eq:gain}. At all sufficiently late occurrences of
$(S,x_j)$ we have $Q_0\mid Q$. In the lift of $\nu$ with $U$,
write $U_D$ for the residue specifying $D$ under the
Chinese remainder identification. Draw $r$ uniformly
subject to
\[
                      r\equiv U-U_D\pmod {Q_0}.
\]
This is a stationary coupling of the phases. Conditional
on $r=0$ the input has its law conditional on $D$,
as the number of allowed residues is constant. Choose
the circle phase independently and uniformly.

Optimize the free signs and the test choices on each
piece, resolving ties by a fixed order. The operations
commute with translation when the schedule is retained,
so give a stationary joining. One global choice of $e$
earns at least $B_jd$ on the tied pairs, because
\[
          \tfrac12(|x+y|+|x-y|)=\max(|x|,|y|)
                    \qquad(x,y\in\R)
\]
and the phase calculation~\eqref{eq:pair} still holds.
Free pairs give $\rho_j p$. Average the optimized scores
over the two global sign reversals. This cancels all fixed
letters and gives $H_S^+$ on the sites of $S$, with no
loss on the free and tied pairs. Some global choice
therefore gives
\begin{equation}\label{eq:stagelower}
       \cJ_{Z_l}(\nu)\ \ge\ b_M-\rho_j\Delta+w_*\kappa-o(w_*)
                               \ > b_M
\end{equation}
by~\eqref{eq:calibrated} at the contact point and the
estimate following it, for sufficiently late occurrences, since $\Delta/w_*\to0$.
For any input law with this mask, including the reference,
the same averaging gives at least $\rho_jp+B_jd$ since
$H_S^+\ge0$. This tends to $b_M$ along the stages
with $\sigma=x_j$.

\section{What remains in the closure}\label{sec:closure}

Take strictly increasing primes $T_l\to\infty$ large
enough in Lemma~\ref{lem:grid}, with $h=t\log 2$, and put
\[
          Y_l=[Z_l,T_l],\qquad W=\overline{\bigcup_l Y_l}.
\]
The bounds for $Y_l$ need not pass to the closure of a
union of subshifts. In particular the supports $S$ of the
tests run through arbitrary even sets. We describe the
extra invariant measures explicitly enough to bound both
entropy and score.

\subsection{The background and the test interiors}

For each $\sigma\in\Sigma$ take the pair system with
no tests, a phase modulo two, the circle rotation by
$\omega$ and the two thresholds
$p_\sigma,p_\sigma+2d_\sigma$ for the free, tied and
constant pairs. Allow the adjacent choices at discontinuities,
including the origin of the circle. Include the global
choices as before. Let $P$ be the union of these systems.
It is compact, by retaining the parameter $\sigma$ in
the compact set $\Sigma$ and using the closed rules at
the endpoints. Any ergodic law lifted to this extension
has constant parameter. Along the irrational rotation
each fixed endpoint can be hit at most once, and no
invariant phase law for a fixed parameter charges it.
Thus the counting and pair calculation give, at each
$\sigma$, entropy at most $(t-\eta\sigma^2)\log 2$
and score against $\nu_{M^{(j)}}$ at most
$\rho_j(p_\sigma+d_\sigma+x_jd_\sigma)\le b_{M^{(j)}}$.
The entropy bound is attained at $\sigma=0$. Decomposing
into ergodic laws and using the variational principle gives
\[
          \htop(P)=t\log2,\qquad \cJ_P(\nu_M)\le b_M .
\]

Let $I$ be the system obtained by choosing one background
sign and allowing arbitrary letters on the visits of
$z+j\zeta$ to an interval of length $1/b$. Allow all
phases and either convention at endpoints. This is an
upper bound for the freedom inside large tests, by
Lemma~\ref{lem:lists}. Its entropy is $(\log2)/b$
by uniform distribution. In a reference joining the
rotation is independent of the residues, as before,
and the completed signs are independent of the entire
schedule. Thus
\[
             \cJ_I(\nu_M)\le \rho_j/b<b_M
                     \qquad(M=M^{(j)}).
\]

\subsection{Only boundedly many joins in each limiting word}

Take a limit of points of $Y_l$ with $l\to\infty$ and
fix a window of length $N$. For sufficiently large $l$,
the window meets at most two concatenated words, since
$T_l\to\infty$. In each of them it meets at most one
test, since $Q-L\to\infty$. Outside tests there are
boundedly many pieces of the pair schedule. In the rule
for the remaining circle portions at an even residue $r$,
the position of $z$ in the shortened interval is
\[
                    z-|I_r\cap[0,z)|
\]
for $z\notin I_r$, identifying $\T$ with $[0,1)$.
Its difference from $z$ is at most $\alpha\to0$.
Since $p-p_\sigma\to0$, after extraction of phases
and of a limiting $\sigma$ the resulting pieces thus
belong to the language of $P$. Partial pairs at the
ends can instead be counted as exceptional letters.

Inside each test there are at most $K_b+1$ exceptional
sites beyond the rotation interval of
Lemma~\ref{lem:lists}. On the rest, even at positions
outside $S$, the letters obey the description of $I$.
Taking a subsequence of phases and global signs puts
each resulting piece in the language of $I$.
Consequently, for \emph{every} $N$ the limiting word
splits into at most a fixed number of pieces from
$P$ and $I$ and a fixed number of exceptional letters.
The bounds depend on $b$ but are independent of $N$.

An ergodic measure on $W$ either gives full mass to
one $Y_l$ or is supported almost surely on limits of
the kind just described. In the latter case, at most
$O_b(r)$ positions in a window of length $N$ can start
an $r$-word outside the language of $P\cup I$, allowing
also for the end of the window. Integrating, dividing
by $N$ and letting $N\to\infty$ rules out each such word.
Hence the measure is carried by $P$ or $I$.

\subsect{Conclusion for all the masks}
The variational principle gives $\htop(W)\le t\log2$.
The reverse inequality follows from $Z_l\subset Y_l$
and~\eqref{eq:calent}. Decomposing any reference joining
into ergodic components gives $\cJ_W(\nu_M)\le b_M$.
Apply Lemma~\ref{lem:cuts} to obtain $Y$ with the same
bounds. Indeed every stationary joining has an invariant
output marginal, hence is still carried on $W$ in that
coordinate.

For each limit law of the input the bounds of
Lemma~\ref{lem:lower} apply with every $Z_l$.
For $M=M^{(j)}$ the pair contributions tend to $b_M$
along the stages with $\sigma=x_j$, and for each
nonreference limit law~\eqref{eq:stagelower} gives a
strict improvement at one fixed stage. For a reference
limit the matching upper bound follows by stationary
joinings. This proves Theorem~\ref{th:both}.
For finite words take a subsequence along which the
empirical laws converge. The finite assertion of
Lemma~\ref{lem:lower} and the upper bound following
it give exactly Theorem~\ref{th:finite} for this
construction.

\section{The interval of thresholds at fixed entropy}\label{sec:thresholds}

We now consider signs without zeros. We first prove
necessity for an arbitrary subshift. We then change the
background of the construction, keeping the decisions
on the sets $S$.

\subsection{Why the endpoints are missing}

Let $Y$ be a normality test with threshold $\gamma$ and
entropy $h$. We may replace $Y$ by $Y\cup(-Y)$ without
changing either quantity. Then
\begin{equation}\label{eq:exactjoin}
                       \gamma=\cJ_Y(\Ber).
\end{equation}
Indeed the empirical upper bound gives one inequality.
For the other, take a generic pair for a maximizing
ergodic joining, using the ergodicity of $\Ber$.
Its first name is normal, so its score is $\gamma$.
This uses constancy of the score on \emph{every} normal
input.

Assume $0<h<\log2$. For a stationary joining $(X,Y')$
in~\eqref{eq:exactjoin}, with correlation $\gamma$,
put $E_j=X_jY'_j$. Then
\begin{equation}\label{eq:channel}
 \log2\le h(Y',E)=h(Y',X)
       \le h(Y')+H(E_0)\le h+\HH((1-\gamma)/2).
\end{equation}
This gives $\gamma\le C(h)$. If equality holds then $E$
is independent across time and independent of $Y'$.
For clarity, the conditional entropy of $(Y'_0,E_0)$
given the joint past is at most
$H(Y'_0\mid Y'_{<0})+H(E_0)$. Equality forces
$Y'_0$ to have its own past conditional law even given
the joint past, and $E_0$ to be independent of that
past and of $Y'_0$. Iterating these transition laws
gives the independence assertion. For any nonempty
finite $S$ it follows that
\[
               0=\E\prod_{j\in S} X_j
                =\gamma^{|S|}\E\prod_{j\in S}Y'_j .
\]
Since $\gamma>0$, $Y'$ is itself fair Bernoulli, which
contradicts $h<\log 2$.

For the lower endpoint let $Y'$ have a law on $Y$ of
maximal entropy $h$. Such a law exists by upper
semicontinuity of the entropy, the infimum of continuous
normalized block entropies. Put
\[
      p=\mathbb P(Y'_0=1\mid Y'_{<0}),\qquad u=\min(p,1-p).
\]
Maximally couple the conditional letter with a fair
sign. Explicitly, for $p\ge1/2$ set $X_0=-1$ if $Y'_0=-1$,
and when $Y'_0=1$ give $X_0=1$ probability $1/(2p)$.
Use the reflected rule for $p<1/2$. Apply these rules
stationarily, with fresh independent randomness at
each time. Given the strict past of $Y'$ and the past
randomizations, $X_0$ is fair. Hence $X$ is independent
across time. Its conditional correlation with $Y'_0$
given the past is $2u$. Consequently
\[
        \gamma\ge2\E u\ge2\HH^{-1}(\E\HH(u))
                                    =2\HH^{-1}(h).
\]
At equality strict concavity gives $u=\HH^{-1}(h)>0$
almost surely. Both letters then have conditional
probability at least this constant, so every word has
positive probability by iteration. Closedness forces
$Y$ to be the full shift, again impossible.

At entropy $\log2$ a binary subshift is full, since
omitting even one word gives a strictly smaller entropy
by counting disjoint blocks. It has score one on every
input of signs. At entropy zero the score on a normal
input is zero by independence. By \cite[Proposition~12.2 and its proof]{Bohr}
there is a sign sequence generic for an ergodic zero
entropy law whose prefix correlations with all points
of this particular system tend uniformly to zero.
This sequence is not normal, so the score cannot be a test.

\subsection{A background of smaller entropy}

Fix $h,\gamma$ satisfying~\eqref{eq:range}. Choose $r<h$
with $C(r)>\gamma$. There is a finite dictionary
$\cD\subset\pmone^m$ with
\begin{equation}\label{eq:dict}
  \frac1m\log|\cD|\le r,\qquad
  a_*=\frac1m\E\max_{v\in\cD}\sum_{j<m}\xi_j v_j>\gamma .
\end{equation}
Indeed choose $d\in(0,1/2)$ with $\log2-\HH(d)<r$ and
$1-2d>\gamma$. Sample $\lfloor\exp(mr)\rfloor$ independent
uniform words. For any fixed input the probability for
one word to lie in its Hamming ball of radius
$\lfloor md\rfloor$ is at least
$\exp(m(\HH(d)-\log2-o(1)))$, by Stirling's formula.
The probability that the entire list misses the ball
tends to zero. Averaging gives~\eqref{eq:dict}.

Take $b$ with $1/b<\min(\gamma,h/\log2)$. List the same
supports $S$ as in Section~\ref{sec:calendar}. Let $L$
now be the smallest positive multiple of $m$ with
$S\subset[0,L)$, and $Q>2L$ a multiple of $m$ chosen
arbitrarily large, with $L/Q\to0$. At each stage use the
first $L$ sites of each period of length $Q$ for a test
as before. Split the rest into cells of length $m$.
On a fraction
\begin{equation}\label{eq:theta}
         \theta=\frac{\gamma-Q^{-2}-a_S/Q}{a_*(1-L/Q)}
\end{equation}
of those cells use the dictionary, independently cell
by cell. The fraction is in $(0,1)$ for $Q$ large.
To implement it, advance an irrational circle rotation
at every cell, including those inside the tests, and
take the cells outside the tests with phase in $[0,\theta)$.
All remaining sites are fixed at $+1$.

Allow a single global multiplier vector $v\in\pmone^m$
on the dictionary, meaning that in every dictionary cell
we use the coordinatewise products $v u$, $u\in\cD$.
As before, the first coordinate of the test list may be
reversed globally, and all letters together may also be
reversed. Allow all phases and take the closure, giving
stage systems $Z_l$ for this construction.

Their entropy is at most $r+Q^{-1}\log r_S<h$, choosing
$Q$ large. The fair input is independent of the schedule
and the global choices, giving
$\cJ_{Z_l}(\Ber)\le\gamma-Q^{-2}$ by~\eqref{eq:theta}.
For any stationary input law take the schedule independent
of the input and optimize inside each cell and each test.
For every input word of $m$ signs the average optimized
dictionary score over the $2^m$ global multipliers is
exactly $ma_*$. This identity holds also after reversing
all letters. We may therefore average over the multipliers
and the two global signs, getting the even part $H_S^+$
on the tests and zero on the fixed letters. Some pair
of global choices does at least as well. For every
input law the resulting bound from the dictionary alone
tends to $\gamma$. For any law other than $\Ber$, at
the occurrences of an appropriate $S$,~\eqref{eq:gain}
without conditioning gives
\[
                      \cJ_{Z_l}(\nu)
                   \ge\gamma-Q^{-2}+\kappa/Q>\gamma
\]
for sufficiently large $Q$.

Take increasing grid lengths by Lemma~\ref{lem:grid}
and close the union of the resulting shifts. The argument
of Section~\ref{sec:closure} applies with the pair system
replaced by the dictionary background with threshold
$\gamma/a_*$. Indeed $\theta\to\gamma/a_*$, there is
at most one test interval in each bounded window of a
single stage word for large stages, and the grid of
$m$-cells has only finitely many phases. The limiting
background has entropy at most $r$ and fair score at
most $\gamma$. The interior system $I$ has entropy
$(\log2)/b<h$ and fair score at most $1/b<\gamma$.
All these statements allow boundary phases as before.

\subsection{Adding exactly the requested entropy}

The resulting system may have too little entropy.
Choose $p$ with $\HH^{-1}(h)<p<\gamma/2$. For $n$ large,
the list of words of length $n$ having at most $pn$
negative letters has cardinality $K$ with $\log K>nh$.
On a grid of $n$-cells use this list on a fraction
$nh/\log K$ of the cells, selected by a threshold on
an irrational rotation as above. Use constant positive
letters elsewhere. Take all phases, the closure and
the global sign reversal. Counting complete cells at
a fixed phase gives the lower bound $h$ on entropy,
and the linear complexity of the schedule and uniform
distribution give the matching upper bound.

The fair score of this system in stationary joinings
is at most $2p<\gamma$. On each ergodic component of
the lifted joining the background sign is constant.
It has zero correlation with the fair input, and the
changes have density at most $p$. Adjoin this system by
a finite union and apply Lemma~\ref{lem:cuts}. The result
has entropy exactly $h$. The upper bound for the fair
law and the lower bounds from the stages prove the
remaining parts of Theorems~\ref{th:range}
and~\ref{th:finite}, by Lemma~\ref{lem:lower} and the
same subsequence argument as before.

To spell out the covering assertion, the minimum of
$F_Y(u)$ on sign words of length $n$ tends to $\gamma$.
The lower limit follows by choosing minimizing words
and the upper limit by taking prefixes of any normal
sequence. Since $F_Y$ is one minus twice the normalized
distance, this also gives the asserted description of
all asymptotically farthest words.

\section{A worst input without a worst law}\label{sec:dist}

We prove Theorem~\ref{th:distance}. For signs,
\[
                   D_Y(\nu)=\frac{1-\cJ_Y(\nu)}2 .
\]
The function $\cJ_Y$ is upper semicontinuous by compactness
of the space of stationary joint laws. A minimum can
therefore fail to be attained. We will arrange an upward
jump at its only possible minimizer, the fair Bernoulli
law. To control the orbit versions of the same problem
we will also need actual limiting correlations.

\subsection{If there is a maximizing law}

First note an elementary fact about the second part of
\cite[Question~1]{Young}. Whenever a maximizing law exists,
almost every ergodic component of it also maximizes.
One can deduce this from convexity and lower semicontinuity
\cite[Lemma~1.7]{Young} by Jensen's inequality. Here is a
direct argument giving the barycentric identity in full.

Let $\pi:(E,U)\to(B,S)$ be a continuous factor map of
compact metric systems, and let $f:E\to\R$ be continuous.
For a stationary law $\nu$ on $B$ write $\psi(\nu)$ for the
minimum integral of $f$ over stationary lifts of $\nu$.
Set
\[
       f_n=\frac1n\sum_{i=0}^{n-1}f\circ U^i,\qquad
       g_n(b)=\min_{\pi(z)=b}f_n(z).
\]
The sublevel sets of $g_n$ are compact, so $g_n$ is
Borel. As in~\eqref{eq:stationary},
\begin{equation}\label{eq:fibre}
             \psi(\nu)=\lim_n\int g_n\dd\nu.
\end{equation}
Indeed each integral is at most $\psi(\nu)$. The law
of $(b,g_n(b))$ for $b$ of law $\nu$ is supported on the
compact image of $(\pi,f_n)$. Lift it to a probability
on $E$ by this map, using the compactness argument in
Section~\ref{sec:transfer}. Average that lift over the
first $n$ iterates of $U$. The resulting probability
projects to $\nu$ and integrates $f$ to $\int g_n\dd\nu$.
Every limit is stationary, proving~\eqref{eq:fibre}.

For any decomposition $\nu=\int\nu'\dd\tau(\nu')$ into
stationary laws, bounded convergence now gives
$\psi(\nu)=\int\psi(\nu')\dd\tau(\nu')$. Taking the
ergodic decomposition proves the assertion. It is
existence itself that fails in the example below.

\subsection{From upper limits to limits}

Let $W$ be the subshift just before applying
Lemma~\ref{lem:cuts} in either construction. Write
$b$ for the threshold, with a fixed mask law. We keep
the notation $Y$ for the result of that lemma.

\begin{lem}\label{lem:limit}
If the empirical laws of $|a|$ for ordinary prefixes tend
to the prescribed mask law, then for every $|c|\le b$
there is a point $y\in Y$ such that
\[
               \lim_{N\to\infty}\frac1N\sum_{n<N}a_n y_n=c .
\]
\end{lem}

\begin{proof}
The lower bound in Theorem~\ref{th:finite} holds for
$W$ itself, since only the grid systems were used in
proving it. Cut the input just before the sites
$1,4,9,\ldots$. These cuts satisfy the rule of
Lemma~\ref{lem:cuts}, since $r$ distinct positive squares
span at least $r^2-1$ edges between the first and last.

On each resulting interval of length $l$ and input
word $u$, take a word of $W$ attaining the maximum
$lF_W(u)$. We claim that the sum of the shortfalls
$l(b-F_W(u))_+$ on complete intervals in $[0,N)$ is
$o(N)$. For signs this follows immediately from the
uniform lower bound $F_W(u)\ge b-o(1)$ on long words.
For a general mask form the distribution of empirical
mask laws of the complete intervals, weighted by their
lengths and normalized by their total length. Use
periodic extension within each interval. Every limiting
distribution has barycenter the prescribed mask law,
since for each fixed window only $O(\sqrt N)$ positions
are affected by joins, the unfinished interval or the
initial endpoint. All laws in the distribution are
stationary. The prescribed mask law is ergodic and thus
extreme, so the only limiting distribution is the point
mass there. The claim follows from the finite lower bound.
Indeed for each $\eps>0$, sufficiently long words with
mask law sufficiently close to the prescribed one have
$F_W(u)\ge b-\eps$ by contradiction with that bound.

Choose either the maximizing word or its negative on
each interval. If the running sum exceeds the target
$c$ times the elapsed length, take the negative, and
otherwise take the positive. Until the error changes
sign its magnitude increases by at most the shortfalls.
At a crossing its magnitude is at most twice the length
of the last interval. The longest interval meeting
$[0,N)$ is $O(\sqrt N)$, so the error is $o(N)$ also
between cuts. Extend the initial piece to the left in
$W$. This gives a point of $Y$ as required.
\end{proof}

\subsection{An extra system invisible on periodic inputs}

\begin{lem}\label{lem:balanced}
For $0<h<\log2$ and $r<C(h)$ there is a symmetric binary
subshift $Z$ with $\htop(Z)<h$ and $\cJ_Z(\Ber)>r$ such that
for each positive integer $q$,
\begin{equation}\label{eq:balance}
             \lim_{N\to\infty}\sup_{z\in Z}
                   \left|\frac1N\sum_{n<N}z_{qn}\right|=0.
\end{equation}
\end{lem}

\begin{proof}
Start with a symmetric dictionary $\cD_0$ of length $m_0$
and rate below $h$ whose mean optimal normalized score
on fair signs is $a_0>r$. Use~\eqref{eq:dict} with slack
in the rate, since adjoining all negatives costs at
most $(\log2)/m_0$. Choose $\eps_k>0$ for $k\ge1$ with
$\sum\eps_k<a_0-r$.

At step $k$ form a list of length-$L$ words from all
concatenations of the previous dictionary $\cD_{k-1}$,
where $L$ is a multiple of $m_{k-1}$ and $k!$.
Take an even $R$ and form $\cD_k$ of length $m_k=RL$
by concatenating $R$ words from this list, requiring
that each word and its negative occur equally often.
This preserves symmetry.

For $R$ large the mean optimal normalized score $a_k$
satisfies $a_k\ge a_{k-1}-\eps_k$. On fair input,
first optimize independently on the $R$ pieces of length
$L$, breaking ties uniformly. The chosen words are
independent with a symmetric distribution. Their mean
score per site is $a_{k-1}$. Keep matched pairs of words
and their negatives. The expected number of unmatched
pieces is $o(R)$ by the law of large numbers for the
fixed finite list. This number is even, so replace the
unmatched pieces by arbitrary opposite pairs. The mean
loss per site is $o(1)$.

The shifts of free concatenations of each $\cD_k$ with
arbitrary global phase are nested. Each has fair
stationary score at least $a_k$, by independent block
optimization and stationarization of the phase. Passing
to a limit of joint laws gives the same strict lower
bound $a_0-\sum\eps_k>r$ for their intersection $Z$.
Its entropy is bounded by the initial rate.
For $q\mid k!$, every entire word of $\cD_k$ has sum
zero on each residue class modulo $q$, by cancellation
of matching length-$L$ pieces. Only the two end words
can contribute in~\eqref{eq:balance}, proving the uniform
limit.
\end{proof}

\subsection{Removing the maximizing measure}

Take the sign test $Y$ of Theorem~\ref{th:range}.
It already has
\[
         \cJ_Y(\Ber)=\gamma,\qquad
         \cJ_Y(\nu)>\gamma\quad(\nu\ne\Ber)
\]
for stationary sign laws. Indeed the stage joinings
are available inside $Y$ itself. This proves uniqueness
in Theorem~\ref{th:distance}. Now use Lemma~\ref{lem:balanced}
with $r=\gamma$, and apply Lemma~\ref{lem:cuts} to $Y\cup Z$
to obtain $\widehat Y$. The entropy is still $h$.
Every input law has $\cJ_{\widehat Y}(\nu)>\gamma$,
using $Z$ for the fair law and $Y$ otherwise.

Take periodic sign sequences $p_l$ with orbit laws
$\nu_l$ tending to $\Ber$, for instance periodic
repetitions of longer and longer prefixes of a normal
sequence. By~\eqref{eq:balance}, the score in any
stationary joining of a periodic input with $Z$ is zero.
The invariant output marginal on $\widehat Y$ is supported
on $Y\cup Z$. On the invariant part outside $Y$, replace
the joining by the product of its input marginal and a
symmetric invariant probability on $Y$. This does not
change the score. It follows that
\[
        \cJ_{\widehat Y}(\nu_l)=\cJ_Y(\nu_l)
                           \longrightarrow\gamma
\]
by upper semicontinuity and the lower bound.
Hence the supremum of $D_{\widehat Y}$ over stationary
laws is $d$ and is not attained.

\subsect{An individual worst input}
For each $l$ choose $L_l$ such that every segment $u$
of $p_l$ of length at least $L_l$ has
\[
               F_{\widehat Y}(u)
                 \le \cJ_{\widehat Y}(\nu_l)+1/l .
\]
Otherwise the joint empirical upper bound of
Section~\ref{sec:transfer} gives a contradiction, since
every long segment of a fixed periodic input has empirical
law approaching its orbit law. Choose $N_l\ge 2^l L_l$
with $N_{l+1}\ge2N_l$. On $[N_l,N_{l+1})$ copy $p_l$,
and fill in the finite initial part arbitrarily. Call
this input $a$.

The unnormalized maxima are subadditive under concatenation.
Every sufficiently late complete piece has normalized
maximum at most $\gamma+o(1)$. The last piece either
has the same bound or has length less than $L_l$ and
hence negligible proportion. The lower bound for $W$
now gives
\begin{equation}\label{eq:worst}
      F_{\widehat Y}(a_{[0,N)})\longrightarrow\gamma .
\end{equation}
The same is true for $Y$, so $a$ is normal by
Theorem~\ref{th:finite}. Equation~\eqref{eq:worst}
also gives the required lower bound on the covering
radii of $\widehat Y$, the upper bound following from
$Y\subset\widehat Y$. Every response has lower limiting
mismatch at least $d$ against $a$. On every input,
Lemma~\ref{lem:limit} gives a response with actual
limiting mismatch $d$. This proves Theorem~\ref{th:distance}.

In the notation of \cite[Notation~0.1]{Young}, use the
projection of the product onto the input and the cost
$\ind_{\{A_0\ne y_0\}}$. All four values $\alpha,\beta,
\gamma,\delta$ in that notation equal $d$ in each example.
Indeed the stationary supremum and finite-word limit
were computed above. For the two orbit versions the
same response with an actual limit gives the upper bound,
and~\eqref{eq:worst} gives the lower bound even for the
lower limit of the cost of every response.

\subsection{Removing the minimizing laws for all the masks}

The same addition works for Theorem~\ref{th:both}.
In fact $x_2<1/2$, since the sum of $1/(p^2-1)$ over
odd primes is strictly less than the sum over all odd
integers greater than one, which telescopes to $1/4$.
Use the lower bound of one minus the sum for the product
over odd primes in~\eqref{eq:prob}, then the factor $2/3$
at two. Also $C((\log2)/2)>3/4$ by direct substitution.
By concavity of $C$,
\[
  \sup_{j\in\mathcal I}\frac{b_{M^{(j)}}}{\rho_j}
     \le t+x_2d_* <t+\tfrac12\min(t,1-t)<C(t\log2).
\]
Take $Z$ with fair score above this supremum. Adjoining
an independent mask to its fair joining raises the
available score strictly above $b_M$ for each reference
law. All other laws with the given mask already have a
strict improvement in the original $Y$.

For each fixed $M$, multiply the periodic inputs of laws
$\nu_l$ above by an independent copy of $M$. The resulting
laws tend to $\nu_M$. Their stationary scores against
$Z$ are zero. Indeed one can lift a joining to the
underlying periodic sign and residue coordinates by
conditional independence over the input. Truncating
the mask to finitely many primes gives periodic inputs
with zero score by~\eqref{eq:balance}, and the error
at one site tends to zero in $L^1$. This remains valid
on any invariant part of the joining, by restricting
the lift and bounding the unnormalized error by the
original one. Replacing the part outside $Y$ as above
and using upper semicontinuity shows that the infimum
of $\cJ_{\widehat Y}$ on the laws with that mask is still
$b_M$. No such law attains it.

\section{Liouville signs on power-free integers}\label{sec:arith}

Let $\lambda(n)=(-1)^{\Omega(n)}$, where prime factors
are counted with multiplicity, let $\mu$ be the M\"obius
function and put
\[
       q(n)=\lambda(n)\lambda(n+1)\lambda(3n+1)\lambda(3n+2)
       \qquad(n\ge1).
\]
Use the sequence $a_j=a(j+1)$ for $a=\lambda,q,\mu$.

\begin{cor}\label{cor:arith}
Take $Y$ from Theorem~\ref{th:both}. For ordinary prefix
averages, and for the normalized harmonic averages
\[
         \frac{\sum_{U<n\le V}a(n)y_{n-1}/n}
              {\sum_{U<n\le V}1/n},\qquad V/U\longrightarrow\infty,
                 \quad U\ge1,
\]
the three scores are respectively
\[
                   t,\qquad t,\qquad
                     \rho t+(\rho-\rho_{\mathrm{adj}})d_* .
\]
More generally, for all integers $j\ge2$, multiplying
either $\lambda$ or $q$ by the $j$-free indicator gives
score $b_{M^{(j)}}$ from~\eqref{eq:two}.
For harmonic averages one can take any fixed sequence
of real endpoints as above, or the upper limit over all
such windows. A single $y$ can attain all these scores
for prefix averages and for any prescribed countable
list of sequences of harmonic windows, in the sense of
the upper limits in~\eqref{eq:score}.

For each weight separately, let $b$ denote its score.
The possible \emph{limits} of the signed prefix correlations
are precisely $[-b,b]$. For each $c$ in this interval
one can choose a point giving limit $c$ both on prefixes
and on all the harmonic windows above.
\end{cor}

\begin{proof}
We use the ordinary affine Liouville correlation theorem
of Vojdanovski \cite[Theorem~1]{V}, for fixed positive
leading coefficients and pairwise distinct roots.
It gives~\eqref{eq:chowla} for $\lambda$ on prefixes.
For $q$, complete multiplicativity gives
\[
                     q(n)=\prod_{j=0}^3\lambda(3n+j),
\]
since the two extra factors of $\lambda(3)$ cancel.
In a product over distinct translates of $q$, remove
repeated factors in pairs. The smallest offset occurs
just once. The remaining forms all have slope three
and distinct roots, so the same theorem applies.

For $\mu$ write $\mu(n)=\lambda(n)\mu^2(n)$.
The mask $\mu^2$ is the case $j=2$ of the $j$-free
indicator. For each fixed $j$ and finite set of offsets,
truncate the tests to primes at most $P$. This gives
a periodic mask with the corresponding finite residue
law in~\eqref{eq:mirsky}. The affine theorem on each
fixed progression gives cancellation for any nonempty
product of distinct translates of $\lambda$ or of $q$
multiplied by a function of this truncated mask. For
$q$ we first cancel repeated factors as above. At each
fixed offset, counting multiples of $p^j$ up to the
endpoint $N$ plus the offset bounds the number of errors
by $(N+O(1))\sum_{p>P}p^{-j}$. Letting $P$ increase
gives the mask law and~\eqref{eq:chowla} for each weight.
See also \cite[Theorems~3.1 and 4.1]{ELR} for the
power-free masks and \cite[Lemma~4.6 and Proposition~4.9]{EKLR}
for the Chowla law.

For any bounded sequence $u$ of prefix mean
$L$, write $S(x)=\sum_{n\le x}(u_n-L)=o(x)$.
Partial summation bounds the centered harmonic sum
in absolute value by
\[
       |S(V)|/V+|S(U)|/U+\int_U^V |S(x)|x^{-2}\dd x .
\]
Above a fixed cutoff the integral is at most
$\eps\log(V/U)$ for a sufficiently large cutoff,
and the remaining part is bounded independently of
the endpoints. The denominator is $\log(V/U)+O(1/U)$.
Apply this to every fixed word indicator. The same
empirical laws therefore hold on all the stated
windows. Theorem~\ref{th:both} gives the claims for
each averaging sequence and the simultaneous assertion.
A larger upper limit over all windows would give a
contradicting sequence of windows for the same point.

Finally, Lemma~\ref{lem:limit} supplies a point for
each weight and target $c$. Apply the same partial
summation to $u_n=a(n)y_{n-1}$ for that point. This
proves the simultaneous convergence without having to
select any sequences of windows in advance. The score
bound excludes limits outside the stated interval.
\end{proof}

The same reasoning gives any admissible threshold of
Theorem~\ref{th:range} for both unmasked weights. The
arithmetic theorem supplies their input laws. The
extremal test and the interval of thresholds are
statements about symbolic approximation of those laws.

\par
\subsect{Arithmetic input and assistance}
Vojdanovski's proof with Codex \cite{V} uses the Dirichlet
case of \cite[Corollary~1.2]{OAI}. For the affine Liouville
input we also obtained a Lean~4.35.0 check using the compact
GRH formalization from Alp\"oge's work with Claude
\cite{Alpoge}, as described in \cite[closing note]{Pouly}.
This check does not cover the symbolic or coding arguments
of this paper. OpenAI Codex (GPT-6) provided substantial
assistance with research, proofs, literature searches,
writing, internal review and preparation of the files.
No part is claimed to have been verified and understood
by a human.

\end{document}